\documentclass[11pt,a4paper]{article}

\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{microtype}
\usepackage[margin=2.6cm]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{booktabs,tabularx}
\usepackage{tikz,tikz-cd}
\usetikzlibrary{arrows.meta,positioning,calc}
\usepackage{pgfplots}
\pgfplotsset{compat=1.17}
\usepackage{enumitem}
\usepackage{xcolor}
\usepackage{xurl}
\usepackage[hidelinks]{hyperref}

\newtheorem{proposition}{Proposition}
\newcommand{\hegelquote}[3]{\par\medskip\noindent\begin{minipage}{\linewidth}\begin{quote}\small #1\footnotemark\par\hfill---\,Hegel, \emph{Science of Logic}, #2\end{quote}\end{minipage}\footnotetext{#3}\par\medskip}
\newcommand{\Sk}{\Box}
\newcommand{\Csk}{\bigcirc}

\definecolor{accent}{RGB}{37,99,235}
\definecolor{warn}{RGB}{200,60,40}
\definecolor{quiet}{RGB}{110,110,110}

\title{Reading Lawvere:\\[2pt] \large What Topos-Theoretic Theorems Tell About Hegel's \emph{Logic}}
\author{John Hessler\\[2pt] {\small Relic \{Code\} Lab / Johns Hopkins University}\\ {\small\href{mailto:jhessle1@jhu.edu}{\texttt{jhessle1@jhu.edu}}}}
\date{}

\begin{document}
\maketitle

\begin{abstract}
\noindent Over three decades, the topos-theoretic reading of Hegel developed by F.~William Lawvere (1937--2023) has produced real theorems. Its two key notions are \emph{unity and identity of opposites}, as an adjoint cylinder, and \emph{Aufhebung}, as the least level that resolves a given level. The Aufhebung relation has now been computed exactly for reflexive globular sets ($n\mapsto n+1$), cubical sets ($n\mapsto 2n$), simplicial sets and symmetric simplicial sets ($n\mapsto 2n-1$ above the lowest levels). Menni has also proved that decidable objects and double-negation sheaves are adjoint opposites under general conditions. Yet the philosophical literature on Lawvere and Hegel, notably Rodin (2014), predates most of these results and does not ask what they show. This paper makes that synthesis. It argues for five theses. (1)~Aufhebung, so construed, is determinate: the next stage is fixed by the given one, as Hegel's claim of immanent advance requires. (2)~The size of the step depends on the chosen category of being, which makes the dialectic a schema with many models rather than one necessary sequence. (3)~Sublation is the passage from being built up from below (skeletal) to being fixed by one's boundaries (coskeletal), which gives a precise sense to Hegel's double meaning of \emph{aufheben}. (4)~Logical oppositions turn out to be objective oppositions, which realises Lawvere's merger of subjective and objective logic. (5)~Hegel's opening, Being--Nothing--Becoming, is a theorem in some toposes and false in others. The paper ends by relating this reading to Menni's work on levels and co-Heyting boundaries, and to modal homotopy type theory.
\end{abstract}

\section*{A Note on How this Came to Be}

Sometimes there are works that have been gestating and forming in our minds for decades. The one presented here began, in a 24 hour New York City diner, on Lexington Avenue on the Upper East Side. It was here, in early 1990, where I spent weeks, often the only person in the place, at least until the bars closed at 2 or 3 in the morning, where I first read the complete thousand page text of Hegel's \emph{Science of Logic}. I took perhaps 200 pages of notes.

At the time, I was working in the bookstore, Books \& Co., where I met my future wife Katia, and whom, on one of our first `dates', I forced to travel to another bookstore up by Columbia University, Barnard Book Forum (I would later work there), where I needed---just had to have---could not live for another moment without---the copy of Hegel's \emph{Early Theological Writings}, which I knew they had on their shelves and that I was afraid they might sell before the next day if I did not get there.

The content of Hegel's \emph{Logic} has been in my intellectual baggage ever since those moments and has appeared in my thoughts from time to time. I took courses in reading German so I might engage with the original (this did not work)---and hence the A.~V. Miller translation became an often opened, annotated and tattered companion. It was not until I encountered the work of William Lawvere however, sometime in 2010, that I understood what it was all for.

\section{Introduction}

In 1992 Lawvere predicted that category theory would give dialectical philosophy ``precise form with disputable mathematical models'' for old distinctions: general and particular, being and becoming, quantity and quality. Thirty years on, the prediction has half come true. The mathematical half has delivered. Several of Lawvere's Hegelian notions now have exact definitions, open problems and published solutions. The philosophical half has not followed. The commentators who take Lawvere's Hegelianism seriously wrote before the main results, and none of them asks what the results \emph{show}.

The two halves have drifted apart for an understandable reason. Most of the papers that compute the Aufhebung relation in toposes of simplicial or symmetric sets treat ``Aufhebung'' as a name: they credit Lawvere for the question and move on to combinatorics. The main exception is Matías Menni, whose work on levels, boundaries and dimension keeps Lawvere's Hegelian motivation explicitly in view (Menni 2019, 2024a). The philosophers, meanwhile, discuss Lawvere's \emph{programme}: his critique of Hilbert-style axiomatics, his distinction between objective and subjective logic, his hope of overcoming the split between analytic and continental philosophy. They do not discuss the theorems that programme has produced.

This paper closes the gap. My claim is modest in one way and ambitious in another. It is modest because I do not argue that topos theory \emph{is} Hegel's logic, or that Hegel foresaw it. It is ambitious because I argue that the theorems settle, or at least sharpen, questions Hegel scholars care about: whether the dialectical advance is immanent, whether it is unique, what sublation preserves, and whether the logic describes one world or many.

The plan is as follows. Section~\ref{sec:programme} sets out Lawvere's definitions. Section~\ref{sec:proved} surveys what has been proved. Section~\ref{sec:reception} reviews the philosophical reception and locates the gap. Section~\ref{sec:theses}, the core, draws five theses from the results. Section~\ref{sec:objections} takes up objections. Section~\ref{sec:directions} sketches three lines of further work. The first builds on Menni's results connecting levels with Lawvere's co-Heyting boundaries, and reads his distinction between the successor of a level and its Aufhebung against Hegel's two determinations of the limit.

\section{Lawvere's programme}\label{sec:programme}

\subsection{Objective and subjective logic}

Hegel separates \emph{subjective} logic (concept, judgement, syllogism) from \emph{objective} logic, which is closer to a theory of being. Lawvere's reading, set out most explicitly in ``Tools for the advancement of objective logic'' (1994), is that the universal constructions of category theory, adjunctions above all, are the formal shape of objective logic. Ordinary deduction about the objects those constructions produce is then subjective logic. On this view the hierarchy is inverted. Inference is no longer the core of logic; it is a derived layer inside the theory of structure.

\subsection{Unity and identity of opposites}

An adjunction is a duality, but not every duality is an opposition. Lawvere's candidate for a genuine \emph{unity and identity of opposites} is the \textbf{adjoint cylinder}: an adjoint triple
\[
  i_! \dashv i^* \dashv i_* \colon \mathcal{A} \rightleftarrows \mathcal{E}
\]
in which both outer functors are fully faithful. The two inclusions are the opposites. They embed the same category $\mathcal{A}$ into $\mathcal{E}$ in two opposed ways, one left adjoint and one right adjoint. Their composites with $i^*$ give an idempotent comonad and an idempotent monad on $\mathcal{E}$:
\[
  \Sk_i := i_!\, i^* \;\dashv\; \Csk_i := i_*\, i^* .
\]
The unity is the canonical map $\Sk X \to X \to \Csk X$ that every object carries between its two poles (Figure~\ref{fig:cylinder}). Lawvere's simplest example is the triple \emph{empty} $\dashv$ \emph{point}, which he reads as nothing and being. In cohesive toposes the triple $\textstyle\int \dashv \flat \dashv \sharp$ gives the opposition of discrete and codiscrete. Menni later named such configurations UIAOs: unities and identities of adjointly opposites.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[>=Stealth]
  \node[draw,rounded corners,minimum width=2.8cm,minimum height=2.4cm,align=center] (A) at (0,0) {$\mathcal{A}$\\[-1pt]{\small\color{quiet} the level}};
  \node[draw,rounded corners,minimum width=2.8cm,minimum height=2.4cm,align=center] (E) at (9.4,0) {$\mathcal{E}$\\[-1pt]{\small\color{quiet} the topos}};
  \draw[->] ($(A.east)+(0,0.75)$) -- node[above,font=\small]{$i_!$: embeds $\mathcal{A}$ on the left} ($(E.west)+(0,0.75)$);
  \draw[<-] ($(A.east)$) -- node[above,font=\small]{$i^*$: restricts back to $\mathcal{A}$} ($(E.west)$);
  \draw[->] ($(A.east)+(0,-0.75)$) -- node[above,font=\small]{$i_*$: embeds $\mathcal{A}$ on the right} ($(E.west)+(0,-0.75)$);
  \node[font=\small,color=quiet] at (4.7,-1.6) {$i_!\dashv i^*\dashv i_*$, with $i_!$ and $i_*$ both fully faithful};
  \node[draw,rounded corners,minimum width=3.2cm,minimum height=1.5cm,align=center] (S) at (0,-3.4) {$\Sk X$\\[-1pt]{\small\color{quiet} skeleton: built up}\\[-3pt]{\small\color{quiet} from level-$i$ data}};
  \node[draw,rounded corners,minimum width=3.2cm,minimum height=1.5cm,align=center] (X) at (4.7,-3.4) {$X$\\[-1pt]{\small\color{quiet} any object of $\mathcal{E}$}};
  \node[draw,rounded corners,minimum width=3.2cm,minimum height=1.5cm,align=center] (C) at (9.4,-3.4) {$\Csk X$\\[-1pt]{\small\color{quiet} coskeleton: fixed}\\[-3pt]{\small\color{quiet} by level-$i$ data}};
  \draw[->] (S) -- node[above,font=\small,color=quiet]{counit} (X);
  \draw[->] (X) -- node[above,font=\small,color=quiet]{unit} (C);
\end{tikzpicture}
\caption{The adjoint cylinder (after Lawvere 1996). The two inclusions are the opposites. Their composites with $i^*$ give each object two poles, its skeleton and its coskeleton, and the unity is the path between them.}
\label{fig:cylinder}
\end{figure}

\subsection{Levels}

When $\mathcal{E}$ is a topos and the inclusions are geometric, the configuration above is an \emph{essential subtopos}. Lawvere calls these \textbf{levels}. Kelly and Lawvere (1989) showed that the essential subtoposes of a topos form a complete lattice. An object is \textbf{$i$-skeletal} if $\Sk_i X \cong X$, and \textbf{$i$-coskeletal} (an $i$-sheaf) if $\Csk_i X \cong X$. In simplicial sets the levels are exactly the dimensions $-\infty < 0 < 1 < \dots < \infty$, and these notions reduce to the familiar $n$-skeletal and $n$-coskeletal simplicial sets. Lawvere's proposal in ``Some thoughts on the future of category theory'' (1991) is to \emph{identify dimensions with levels}. The question of what the dimensions are in a given topos then becomes a question about its lattice of levels.

\subsection{Aufhebung}

One level $i$ is \textbf{resolved} by a higher level $j$ (written $i \ll j$, or ``$j$ is way above $i$'') when every $i$-skeletal object is $j$-coskeletal:
\[
  i \ll j \iff \Csk_j\, \Sk_i \simeq \Sk_i .
\]
The \textbf{Aufhebung} of $i$ is the least level that resolves it, when such a level exists. Lawvere introduced the term deliberately. The opposition at level $i$, between what is built from $i$-data and what is determined by $i$-data, is overcome at the Aufhebung. There everything that was merely constructed at level $i$ becomes determined, while still being preserved as itself. Hora, Kamio and Maehara (2025) give a useful gloss. Skeletality measures how well a structure is recovered from small \emph{quotients}, and coskeletality how well it is recovered from small \emph{substructures}. The Aufhebung quantifies how these two measures interact.

\section{What has been proved}\label{sec:proved}

The Aufhebung relation is now known exactly in every topos of combinatorial spaces that has been seriously studied, and in a few it is known to fail. Table~\ref{tab:results} collects the results.

\begin{table}[ht]
\centering\small
\begin{tabularx}{\textwidth}{@{}>{\raggedright\arraybackslash}p{3.0cm} >{\raggedright\arraybackslash}p{2.3cm} >{\raggedright\arraybackslash}X >{\raggedright\arraybackslash}p{4.3cm}@{}}
\toprule
Topos & Basic shapes & Aufhebung of level $n$ & Source \\
\midrule
Reflexive globular sets & globes & $n+1$ & Roy (1997); Kennett et al.\ (2011), Ex.~1.1 \\
Cubical sets & cubes & $0\mapsto 1$; $2n$ for $n\ge 1$ & Kennett et al.\ (2011), Thms 2.12, 2.14 \\
Simplicial sets & simplices & $0\mapsto 1$, $1\mapsto 2$; $2n-1$ for $n\ge 2$ & Kennett et al.\ (2011), Thms 3.19, 3.21 \\
Cyclic sets & cyclic simplices & between $2n-1$ and $2n+1$ & Kennett et al.\ (2011), Cor.~3.22 \\
Symmetric simplicial sets & finite non-empty sets & $-\infty\mapsto 0$, $0\mapsto 1$, $1\mapsto 2$, $2\mapsto 4$; $2n-1$ for $n\ge 3$ & Hora et al.\ (2025) \\
Cohesive sheaf toposes & --- & $\flat\dashv\sharp$ is the Aufhebung of $\emptyset\dashv *$ & Lawvere--Menni (2015) \\
Sierpinski topos $\mathbf{Set}^{\to}$ & --- & $\flat\dashv\sharp$ does \emph{not} resolve $\emptyset\dashv *$ & nLab, ``Aufhebung'' \\
\bottomrule
\end{tabularx}
\caption{Computed values of the Aufhebung relation.}
\label{tab:results}
\end{table}

Four features of this body of work matter for what follows.

\paragraph{The lattice exists.} Kelly and Lawvere (1989) proved that the essential subtoposes of any topos form a complete lattice. So ``the least level way above $i$'' is a well-posed notion, even if it need not exist in every case.

\paragraph{The bounds are sharp.} The values are not just upper bounds. The history is itself telling. The simplicial upper bound is due to Zaks, in an unpublished 1986 preprint whose title asks the naive question, ``Does $n$-skeletal imply $n+1$-coskeletal?'' The cubical bound is due to Kennett and Zaks (2002), and the examples showing both bounds are optimal are due to Riehl (Kennett et al.\ 2011, \S1). The published paper pairs each upper bound with explicit counterexamples showing it cannot be improved. In cubical sets, for instance, an $n$-skeletal cubical set can contain a $2n$-sphere with no filler, so it need not be $(2n-1)$-coskeletal (Kennett et al.\ 2011, Ex.~2.13). Hora, Kamio and Maehara get their lower bounds the same way, from unfillable cycles built out of equivalence relations. Their upper bounds come from an unexpected source, a theorem about graphs: high minimum degree forces a graph to be ``propagative''. Their paper solves the fourth of seven open problems Lawvere posed in 2009. The topos there, presheaves on non-empty finite sets, is the classifying topos for Boolean algebras.

\paragraph{The first step is general.} For any topos, the Aufhebung of the lowest level is the least \emph{dense} subtopos. When the double-negation subtopos $\mathcal{E}_{\neg\neg}$ is a level, it coincides with that Aufhebung. In symmetric sets this first Aufhebung is level~0. The objects of level $-\infty$ are just the empty set, which is 0-coskeletal but not $(-\infty)$-coskeletal (Hora et al.\ 2025, Prop.~2.4.2). In cohesive settings the corresponding result is that $\flat\dashv\sharp$ resolves $\emptyset\dashv *$ exactly when $\sharp\emptyset\simeq\emptyset$. This holds in cohesive sheaf toposes, and since $\mathbf{Set}$ is an atom of the lattice the resolution is minimal. It fails in the Sierpinski topos.

\paragraph{Opposites can be proved opposite.} Menni's ``The unity and identity of decidable objects and double-negation sheaves'' (2018) starts from two subcategories that any topos has for purely logical reasons. One is the decidable objects, those whose equality satisfies excluded middle. The other is the double-negation sheaves. Menni gives sufficient conditions under which these two subcategories are the left and right inclusions of a single UIAO. Under those conditions they are literally adjoint opposites, with one geometric morphism $\mathcal{E}\to\mathcal{S}$ as their unity. This continues Menni's wider programme on levels in toposes of spaces, which includes joint work with Lawvere (2015) and with Marmolejo on the level just above~0 (2019), and his work on boundaries and dimension discussed in Section~\ref{sec:boundaries} (Menni 2019, 2024a, 2024b).

One more case completes the picture. A \emph{quintessential} localization, where the two inclusions coincide, is its own Aufhebung. The opposition there is degenerate: the two poles are the same, and there is nothing left to resolve.

\section{The philosophical reception}\label{sec:reception}

The philosophical literature has engaged Lawvere's \emph{programme} closely but his \emph{theorems} hardly at all. Four bodies of work are relevant.

\paragraph{Rodin.} Andrei Rodin's \emph{Axiomatic Method and Category Theory} (Synthese Library, 2014; preprint 2012) is the most serious treatment. Its chapter on Lawvere includes a section on categorical logic and Hegelian dialectics. Rodin argues two things. First, Lawvere's Hegelian outlook is essential to understanding his work, including his axiomatisation of topos theory. Second, Lawvere's break with analytic philosophy goes too deep for his project to count as a mere ``formalisation of Hegel's dialectics by means of modern logic''. I accept both points. But Rodin's discussion concerns the programme as a whole: objectivity, the axiomatic method, identity. As far as I can find, it does not engage the level computations. It also predates Menni's UIAO theorem (2018) and the solution of Lawvere's fourth open problem (2025).

\paragraph{Shorter studies.} Nicholas Kluge Corrêa's ``Axiomatic methods: Lawvere's mathematical interpretation of Hegel's logic'' presents Lawvere's readings of equivalence, unity of opposites and \emph{aufheben} as a way past the split between analytic and continental philosophy. Clarence Protin's ``Hegel and Modern Topology'' (2025) extends the approach to homotopy type theory and higher topos theory. Neither works through what the computed results show.

\paragraph{Schreiber and Corfield.} Urs Schreiber's \emph{Differential Cohomology in a Cohesive $\infty$-Topos} uses chains of adjoint modalities, each the Aufhebung of the last, to organise the mathematics of physics in an order he explicitly compares with Hegel's \emph{Logic}. David Corfield's \emph{Modal Homotopy Type Theory} (OUP, 2020) takes up the philosophical side with more caution. This is the most ambitious use of Lawvere's framework. But it is constructive rather than analytic: it builds a chain of modalities rather than asking what the known Aufhebung values reveal.

\paragraph{The formalisation debate.} Separately, a lively literature asks whether Hegel's dialectic can be formalised at all. Elena Ficara's \emph{The Form of Truth} (De Gruyter, 2021) argues that Hegel's logic is non-formalised but not anti-formal. The volume she edited with Graham Priest, \emph{The Formalization of Dialectics} (Routledge, 2024), reviews past attempts and new paraconsistent proposals. This literature mostly treats Hegelian contradiction as a property of propositions, which is why paraconsistent logic is its natural tool. It barely cites Lawvere. One chapter is suggestive for what follows: Paul Redding's on the ``intuitionist and classical dimensions'' of Hegel's ``hybrid logic''. A topos is exactly a setting where an intuitionistic logic contains classical sub-logics, the $\neg\neg$-sheaves and the decidable objects among them.

\paragraph{The gap.} So there are two groups of results that do not talk to each other. One holds precise theorems about Aufhebung and adjoint opposition, which nobody has interpreted. The other holds philosophical arguments about dialectic, which make no use of those theorems. The rest of this paper is an attempt to make them meet.

\section{What the theorems show: five theses}\label{sec:theses}

\subsection*{Thesis 1. The advance is immanent and determinate, and it comes in leaps}

\hegelquote{The one thing needed to \emph{achieve scientific progress} -- and it is essential to make an effort at gaining this quite \emph{simple} insight into it -- is the recognition of the logical principle that negation is equally positive, or that what is self-contradictory does not resolve itself into a nullity, into abstract nothingness, but essentially only into the negation of its \emph{particular} content; or that such a negation is not just negation, but is \emph{the negation of the determined fact} which is resolved, and is therefore determinate negation; [\dots]}{Introduction, ``General concept of logic'' (trans.\ di Giovanni, p.~33; GW~21:38)}{``Das Einzige, um den wissenschaftlichen Fortgang zu gewinnen, und um dessen ganz einfache Einsicht sich wesentlich zu bemühen ist,---ist die Erkenntniß des logischen Satzes, daß das Negative ebenso sehr positiv ist, oder daß das sich Widersprechende sich nicht in Null, in das abstrakte Nichts auflöst, sondern wesentlich nur in die Negation seines besonderen Inhalts, oder daß eine solche Negation nicht alle Negation, sondern die Negation der bestimmten Sache, die sich auflöst, somit bestimmte Negation ist; [\dots]'' German text here and below from the Project Gutenberg transcription of the \emph{Wissenschaft der Logik} (eBook \#6729), in its original orthography.}

Hegel insists that the dialectic needs no new premise from outside. A determination sublates \emph{itself}, and its successor is produced from within. This is the feature that is supposed to distinguish his method from Plato's, where a refuted thesis leaves us waiting for a new one to turn up from somewhere.

Lawvere's definition has exactly this shape. Fix the ambient topos. Then the Aufhebung of a level $i$ is defined from $i$ alone: it is the least level that resolves $i$. If it exists, it is unique. Nothing external chooses it. The theorems of Section~\ref{sec:proved} show that this is not an empty formal possibility. In every case studied the Aufhebung exists and can be computed, and the computation is hard: it took a graph-theoretic propagation theorem to settle symmetric sets.

The values also show that the advance is not gradual. Take symmetric simplicial sets. The Aufhebung map sends $-\infty, 0, 1, 2, 3, 4, 5, \dots$ to $0, 1, 2, 4, 5, 7, 9, \dots$ (Figure~\ref{fig:nodal}). The levels $3, 6, 8, 10$ and so on are never the Aufhebung of anything. The dimension sequence is a smooth quantitative scale, but sublation picks out a sparser line of distinguished points within it. This is strikingly close to the ``nodal line of measure relations'' in Hegel's Doctrine of Measure. There, gradual quantitative change is punctuated by qualitative leaps, and quality and quantity are tied together by a specific rule. Here the rule is explicit: for large $n$, determining an $n$-dimensional structure needs roughly twice its dimension.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[>=Stealth,x=1.08cm]
  \node[font=\small,anchor=east] at (-1.4,1.6) {level $n$};
  \node[font=\small,anchor=east] at (-1.4,0) {Aufhebung};
  \foreach \x/\l in {-1/{-\infty},0/0,1/1,2/2,3/3,4/4,5/5}
    \node[circle,fill=black,inner sep=1.6pt,label={above:{\small $\l$}}] (t\x) at (\x,1.6) {};
  \foreach \x in {0,1,2,4,5,7,9}
    \node[circle,fill=accent,inner sep=1.8pt,label={below:{\small $\x$}}] (b\x) at (\x,0) {};
  \foreach \x in {3,6,8}
    \node[circle,draw=warn,fill=white,thick,inner sep=1.8pt,label={below:{\small\color{warn} $\x$}}] (b\x) at (\x,0) {};
  \draw[quiet] (-1.3,0) -- (9.4,0);
  \foreach \s/\t in {-1/0,0/1,1/2,2/4,3/5,4/7,5/9}
    \draw[->,shorten >=3pt,shorten <=3pt,color=quiet] (t\s) -- (b\t);
  \node[font=\small,color=warn,align=center] at (7,-1.0) {hollow: levels that are never an Aufhebung};
\end{tikzpicture}
\caption{The Aufhebung map in symmetric simplicial sets (Hora, Kamio and Maehara 2025, Thm~3.7.1). Sublation picks out a ``nodal line'' within the dimension scale: levels 3, 6, 8, \dots\ are skipped.}
\label{fig:nodal}
\end{figure}

Two caveats. First, existence is not automatic. The lattice of levels is complete, but the meet of the levels that resolve $i$ need not itself resolve $i$. So ``every determination has a sublation'' is a substantive claim, true in the cases computed and open in general. Second, immanence here is relative to a fixed ambient topos. That leads to the next thesis.

\subsection*{Thesis 2. The size of the step depends on the category of being}

The same level $n$ is resolved at $n+1$ in globular sets, at $2n$ in cubical sets, and at $2n-1$ in simplicial and symmetric sets (Figure~\ref{fig:steps}). Which value obtains depends on the shapes used to probe the space: globes, cubes or simplices. The Aufhebung is therefore not a function of ``dimension $n$'' in the abstract. It depends on the whole category of being in which the level lives. Even among simplex-like shapes the low levels differ: level 2 is resolved at 3 in simplicial sets but at 4 in symmetric simplicial sets. Whether the vertices of a simplex are ordered is enough to change the step.

\begin{figure}[ht]
\centering
\begin{tikzpicture}
\begin{axis}[
  width=0.78\textwidth, height=6.2cm,
  xlabel={level $n$}, ylabel={Aufhebung of level $n$},
  xmin=2.6, xmax=11.8, ymin=0, ymax=22,
  xtick={3,...,10}, ytick={0,4,...,20},
  axis lines=left, grid=major, grid style={gray!20},
  tick label style={font=\small}, label style={font=\small},
  clip=false]
  \addplot[mark=*,mark size=1.6pt,color=quiet,domain=3:10,samples=8] {x+1}
    node[right,font=\small,pos=1]{globular sets: $n+1$};
  \addplot[mark=square*,mark size=1.6pt,color=warn!80!black,domain=3:10,samples=8] {2*x}
    node[right,font=\small,pos=1,yshift=5pt]{cubical: $2n$};
  \addplot[mark=triangle*,mark size=2pt,color=accent,domain=3:10,samples=8] {2*x-1}
    node[right,font=\small,pos=1,yshift=-9pt]{simplicial: $2n-1$};
\end{axis}
\end{tikzpicture}
\caption{The step from a level to its Aufhebung depends on the basic shapes. Values for $n\ge 3$, where the large-$n$ formulas of Kennett et al.\ (2011) and Hora et al.\ (2025) apply; the lowest levels differ.}
\label{fig:steps}
\end{figure}

This bears on a central interpretive question. Does Hegel's \emph{Logic} describe a single necessary sequence of categories, or a pattern that many different subject matters instantiate? The theorems support a precise middle position. \emph{Within} a given topos the sequence is necessary (Thesis~1). \emph{Across} toposes the sequence varies, and it varies in a lawful, computable way. On this reading the dialectic is a schema with many models, just as ``group'' is a schema with many groups.

The monist has one response: there is a privileged topos, the one reality actually instantiates. Schreiber's programme can be read as making this choice, taking cohesive and differentially cohesive $\infty$-toposes as the arena of physics. Even then, the mathematics makes the choice visible as a choice. If Hegel's logic is to be the logic of \emph{this} world, an argument is owed for why this world is cohesive in the required sense rather than, say, globular. That converts a vague question about Hegel's absolute idealism into a sharp one.

\subsection*{Thesis 3. Sublation is the passage from being constructed to being determined by one's boundaries}

\hegelquote{The German ``\emph{aufheben}'' (``to sublate'' in English) has a twofold meaning in the language: it equally means ``\emph{to keep},'' ``to `preserve',\,'' and ``to cause to cease,'' ``\emph{to put an end to}.'' Even ``to preserve'' already includes a negative note, namely that something, in order to be retained, is removed from its immediacy and hence from an existence which is open to external influences. -- That which is sublated is thus something at the same time preserved, something that has lost its immediacy but has not come to nothing for that.}{Book One, Section One, Ch.~1, C.3, Remark (trans.\ di Giovanni, pp.~81--82; GW~21:94--95)}{``Aufheben hat in der Sprache den gedoppelten Sinn, daß es so viel als aufbewahren, erhalten bedeutet, und zugleich so viel als aufhören lassen, ein Ende machen. Das Aufbewahren selbst schließt schon das Negative in sich, daß etwas seiner Unmittelbarkeit und damit einem den äußerlichen Einwirkungen offenen Daseyn entnommen wird, um es zu erhalten.---So ist das Aufgehobene ein zugleich Aufbewahrtes, das nur seine Unmittelbarkeit verloren hat, aber darum nicht vernichtet ist.''}

Hegel stresses the double sense of \emph{aufheben}: to cancel and to preserve. What is sublated does not thereby become nothing. The level theory makes the double sense exact.

An $n$-skeletal object is \emph{constructed from below}: it is glued together from cells of dimension at most $n$. A $k$-coskeletal object is \emph{determined by its boundaries}: every sphere of dimension above $k$ has exactly one filler, so all higher structure is fixed by lower data. Kennett et al.\ isolate the key fact: a degenerate cube or simplex is uniquely determined by its faces (2011, Lemmas 2.11 and 3.18). The Aufhebung of $n$ is the least $k$ at which everything constructed at level $n$ is also determined at level $k$. Nothing is lost: the $n$-skeletal object is still there, unchanged, which is the preserving. What is cancelled is its independence. It no longer has to be given cell by cell, because its boundaries now fix it.

Hora, Kamio and Maehara offer an illuminating gloss in terms of variables. Coskeletality counts how many variables are needed to describe a structure. Equivalence relations, for example, are 2-coskeletal because transitivity involves three variables. On this reading the Aufhebung measures how many variables it takes to \emph{specify} what was \emph{built} from $n$-dimensional pieces. The answer is about twice as many.

\hegelquote{[\dots] the one determination is this: that something is what it is only in its limit. Therefore, the \emph{point} is the limit of \emph{line}, not because the latter just ceases at the point and has existence outside it; the \emph{line} is the limit of \emph{plane}, not because the plane just ceases at it; and the same goes for the \emph{plane} as the limit of \emph{solid}. [\dots] These \emph{limits} are the \emph{principle} of that which they delimit [\dots]. The other determination is the unrest of the something in its limit in which it is immanent, the \emph{contradiction} that propels it beyond itself. Thus the point is this dialectic of itself becoming line; the line, the dialectic of becoming plane; the plane, of becoming total space.}{Book One, Section One, Ch.~2, B(b) ``Determination, constitution and limit'' (trans.\ di Giovanni, p.~100; GW~21:115)}{``Um dieß auf das vorige Beispiel anzuwenden, so ist die eine Bestimmung, daß Etwas, das was es ist, nur in seiner Grenze ist;---so ist also der Punkt nicht nur so Grenze der Linie, daß diese in ihm nur aufhört und sie als Daseyn außer ihm ist;---die Linie nicht nur so Grenze der Fläche, daß diese in der Linie nur aufhört, ebenso die Fläche als Grenze des Körpers. [\dots] Diese Grenzen sind Princip dessen, das sie begrenzen; [\dots] Die andere Bestimmung ist die Unruhe des Etwas in seiner Grenze, in der es immanent ist, der Widerspruch zu seyn, der es über sich selbst hinausschickt. So ist der Punkt, diese Dialektik seiner selbst, zur Linie zu werden, die Linie die Dialektik, zur Fläche, die Fläche die zum totalen Raume zu werden.''}

This connects to Hegel's treatment of the \emph{limit} (Grenze) in the Doctrine of Being. There, something is what it is through its limit, which both separates it from its other and constitutes it. Strikingly, Hegel's own illustrations are dimensional. Each limit lies one dimension below what it bounds, and the ``unrest'' in the limit drives each dimension up into the next. Both movements have exact counterparts here. Menni's notion of an object with skeletal boundaries makes the downward movement precise, and Proposition~\ref{prop:boundary} records its simplicial form (Section~\ref{sec:boundaries}). The upward passage is the Aufhebung, which in the combinatorial toposes is not one step but roughly a doubling. Menni (2024a) shows that these really are two different movements: the ``successor'' of a level, defined through boundaries, differs in general from its Aufhebung. The coskeletal condition is a precise version of ``constituted by its limit''. The theorems add something Hegel could not supply: \emph{how far} one must go before a thing is fully constituted by its limits.

\subsection*{Thesis 4. Logical oppositions are objective oppositions}

\hegelquote{Therefore the earlier determinations which (on the \emph{pathway to truth}) \emph{existed for themselves}, as for instance that of subjective and objective, or also of thought and being, of concept and reality, no matter from what standpoint they were determined, are \emph{now in their truth}, that is, in their unity, \emph{reduced to forms}. [\dots] -- Accordingly, the first division must be between the logic of the \emph{concept} as \emph{being} and of the concept \emph{as concept}, or (if we want to avail ourselves of otherwise familiar, but very indeterminate and therefore very ambiguous expressions) in \emph{objective} and \emph{subjective} logic.}{Introduction, ``General division of the logic'' (trans.\ di Giovanni, p.~39; GW~21:45--46)}{``Damit sind die früher (auf dem Wege zur Wahrheit) für sich seyenden Bestimmungen, wie ein Subjektives und Objektives, oder auch Denken und Seyn oder Begriff und Realität, wie sie in irgend einer Rücksicht bestimmt worden seyn mögen, nun in ihrer Wahrheit, d.i. in ihrer Einheit, zu Formen herabgesetzt. [\dots]---Die Logik wäre hiernach zunächst in die Logik des Begriffs als Seyns, und des Begriffs als Begriffs,---oder indem wir uns der sonst gewöhnlichen, obgleich der unbestimmtesten und darum der vieldeutigsten Ausdrücke bedienen,---in die objektive und subjektive Logik einzutheilen.''}

Lawvere's deepest Hegelian claim is that subjective logic is a part of objective logic, not something laid over it. Menni's theorem gives a clean instance. Decidability and double-negation stability are concepts of \emph{logic}. They concern whether excluded middle holds for equality, and whether a proposition is stable under double negation. Yet under Menni's conditions the decidable objects and the $\neg\neg$-sheaves are the two inclusions of a single unity and identity of opposites. That unity is a geometric morphism, an \emph{objective}, spatial structure that in cohesive cases is the opposition between discrete and codiscrete spaces.

So a distinction drawn inside subjective logic, between classical and merely intuitionistic behaviour, turns out to be the two poles of an objective opposition. This also gives Paul Redding's description of Hegel's logic as a ``hybrid'' of intuitionist and classical dimensions a precise model. The topos is intuitionistic, while its classical parts, the decidable objects and the $\neg\neg$-sheaves, are adjointly opposed poles within it. Each is classical in its own way, and they are held together by one unity.

\subsection*{Thesis 5. Hegel's beginning is a theorem in some worlds and false in others}

\hegelquote{\emph{Being, pure being} -- without further determination. In its indeterminate immediacy it is equal only to itself and also not unequal with respect to another; it has no difference within it, nor any outwardly. [\dots] Being, the indeterminate immediate is in fact \emph{nothing}, and neither more nor less than nothing. [\dots] Their truth is therefore this \emph{movement} of the immediate vanishing of the one into the other: \emph{becoming}, a movement in which the two are distinguished, but by a distinction which has just as immediately dissolved itself.}{Book One, Section One, Ch.~1, A ``Being'' and C.1 ``Unity of being and nothing'' (trans.\ di Giovanni, pp.~59--60; GW~21:68--70)}{``Seyn, reines Seyn,---ohne alle weitere Bestimmung. In seiner unbestimmten Unmittelbarkeit ist es nur sich selbst gleich, und auch nicht ungleich gegen Anderes, hat keine Verschiedenheit innerhalb seiner, noch nach Außen. [\dots] Das Seyn, das unbestimmte Unmittelbare ist in der That Nichts, und nicht mehr noch weniger als Nichts. [\dots] Ihre Wahrheit ist also diese Bewegung des unmittelbaren Verschwindens des einen in dem andern; das Werden; eine Bewegung, worin beide unterschieden sind, aber durch einen Unterschied, der sich eben so unmittelbar aufgelöst hat.''}

The \emph{Logic} opens with Being, Nothing and Becoming. Lawvere's reading takes the lowest level, $\emptyset\dashv *$, as the opposition of nothing and pure being, and its Aufhebung as becoming. In a cohesive topos that Aufhebung is $\flat\dashv\sharp$, the first level at which there are determinate points ($\flat$) and a determinate ``anything goes'' ($\sharp$). So becoming is the first stage at which there are determinate things at all.

The theorems make the reading testable. That $\flat\dashv\sharp$ resolves $\emptyset\dashv *$ is equivalent to the condition $\sharp\emptyset\simeq\emptyset$. This holds in cohesive sheaf toposes and fails in the Sierpinski topos. A discussion on the nForum once observed that a sufficiently cohesive topos where this failed would show the limits of the categorical reading of Hegel. The Sierpinski topos is not sufficiently cohesive, so it does not refute the reading. But it shows that Hegel's opening is not a logical truth: it holds in some categories of being and not others. More generally, the first Aufhebung is always the least dense subtopos, which is the $\neg\neg$-subtopos when that is a level. On this reading, the first determinate stage after pure being is the stage at which classical logic first holds. That is a substantive and, I think, novel interpretive claim about the opening of the \emph{Logic}.

\section{Objections and limits}\label{sec:objections}

\paragraph{The labelling objection.} Calling a construction ``Aufhebung'' does not make it Hegel's. Perhaps Lawvere chose suggestive names and nothing more. The reply is that the names have been fruitful in a way mere labels are not. The Hegelian framing led Lawvere to ask when $n$-skeletal implies $k$-coskeletal. That question turned out to need non-trivial combinatorics and an unexpected graph-theoretic input. The framing also predicted structural features, such as immanent determination and the double sense of preservation and cancellation, which the definitions then have. A label that generates questions whose answers fit its source is doing more than labelling. Still, the objection rightly limits what is claimed. The theorems model a \emph{reading} of Hegel. They do not adjudicate between readings by citing his text.

\paragraph{Too many adjunctions.} Adjunctions are everywhere in mathematics. If every adjunction were a unity of opposites, the reading would be vacuous. But Lawvere's notion is much narrower: an adjoint triple with both outer functors fully faithful, in a topos, with geometric inclusions. Most adjunctions are not of this kind. The theory is falsifiable in the sense that matters: a given pair of subcategories can fail to be adjointly opposite. Menni's theorem needs real hypotheses, and the Sierpinski topos shows that a natural candidate can fail to resolve.

\paragraph{Presuppositionlessness.} Hegel's \emph{Logic} claims to begin without presuppositions. Topos theory presupposes a great deal: a metatheory, a notion of category, the existence of the topos in which levels are computed. This is a real disanalogy, and I do not think it can be fully removed. Two partial replies are available. First, Lawvere's objective logic does not need the topos to be given set-theoretically. It can be presented axiomatically, or internally in a type theory such as modal HoTT, where the modalities are primitive. Second, Thesis~2 already concedes that the dialectic is relative to a category of being. The honest position is that the mathematics models Hegel's logic \emph{as applied}, not its claim to absolute beginning.

\paragraph{Where is contradiction?} For many readers, contradiction is the motor of Hegel's dialectic. Adjunctions contain no contradictions: the opposites are adjoint, not inconsistent. The paraconsistent tradition of Priest and Ficara would say that the categorical reading has simply left out the central thing. This is the strongest objection, and Section~\ref{sec:contradiction} suggests where an answer might come from. Lawvere's co-Heyting boundaries supply a negation that violates non-contradiction in exactly the region where something meets its other, and they arise from the same presheaf toposes in which levels are computed.

\paragraph{Selective evidence.} The cases computed are combinatorial presheaf toposes, chosen because they are tractable. Sheaf toposes of spaces, with their richer and non-presheaf structure, are mostly uncomputed beyond the lowest levels. The theses should be read as claims about where the evidence currently points, not as established for every category of being.

\section{Directions}\label{sec:directions}

\subsection{Boundaries and levels}\label{sec:boundaries}

Lawvere's 1991 note ``Intrinsic co-Heyting boundaries and the Leibniz rule in certain toposes'' belongs to the same programme as levels. In a presheaf topos every subobject lattice is bi-Heyting. So each part $A$ of an object $X$ has a smallest $\mathrm{non}\,A$ with $A \cup \mathrm{non}\,A = X$, and a \textbf{boundary} $\partial A = A \cap \mathrm{non}\,A$. Lawvere's example is directed graphs, where the boundary of a subgraph is the set of its nodes that touch arrows outside it. The boundary of a 1-dimensional part is 0-dimensional. Hegel's own examples of a limit are of exactly this kind: the point bounds the line, and the line the plane (Thesis~3).

The connection between boundaries and levels has been developed by Menni. In ``Monic skeleta, boundaries, Aufhebung, and the meaning of `one-dimensionality'\,'' (2019, \S3) he considers a level $\ell$ with monic skeleta and says that a subobject $u$ of $X$ has \emph{$\ell$-skeletal boundary} when $\top_X \le u \vee (u \Rightarrow \ell X)$, where $\ell X \to X$ is the $\ell$-skeleton. When the subobject lattice is co-Heyting, as in a presheaf topos, this says exactly that $\partial u \le \ell X$. An object has $\ell$-skeletal boundaries when all of its subobjects do. His main result there characterises one-dimensionality through boundaries: if level~1, the Aufhebung of level~0, has monic skeleta, then every quotient of a 0-separated object with discrete boundaries is 1-skeletal, and in several examples, simplicial sets among them, every 1-skeletal object is of this form. In ``The successive dimension, without elegance'' (2024a) he uses skeletal boundaries to define the \emph{successor} of a level in presheaf toposes on categories with split-epi/mono factorizations (Remark~4.12, Theorem~5.3). He shows that in simplicial sets the successor of level $n$ is level $n+1$ (Example~6.4), and observes that it differs from the Aufhebung, which there is $2n-1$. Boundaries in presheaf toposes are treated further in Menni (2024b, \S3). In this language the following statement is a special case of Menni's results.

\begin{proposition}\label{prop:boundary}
Let $X$ be an $n$-skeletal simplicial set and $A \subseteq X$ any subobject. Then $\partial A$ is $(n-1)$-skeletal.
\end{proposition}

\begin{proof}
$\mathrm{non}\,A$ is the subobject generated by the simplices not in $A$. Let $\sigma$ be a non-degenerate simplex of $\partial A$. Then $\sigma$ lies in $A$ and is a face of some simplex $\tau$ not in $A$. By the Eilenberg--Zilber lemma, $\tau$ is a degeneracy of a unique non-degenerate $\rho$, and $\rho$ is not in $A$. Since $\sigma$ is non-degenerate, it is a face of $\rho$. It is a \emph{proper} face, because $\sigma$ is in $A$ and $\rho$ is not. Hence $\dim\sigma < \dim\rho \le n$.
\end{proof}

\begin{figure}[ht]
\centering
\begin{tikzpicture}[scale=1.35]
  \coordinate (p) at (0,0); \coordinate (q) at (1.5,1.3); \coordinate (r) at (1.5,-1.3); \coordinate (s) at (3,0);
  \fill[accent!18] (p) -- (q) -- (r) -- cycle;
  \fill[gray!18] (q) -- (s) -- (r) -- cycle;
  \draw[accent,thick] (p) -- (q) (p) -- (r);
  \draw[quiet,thick] (q) -- (s) -- (r);
  \draw[warn,line width=2.2pt] (q) -- (r);
  \foreach \v in {p,s} \fill[black] (\v) circle (1.6pt);
  \foreach \v in {q,r} \fill[warn] (\v) circle (2.2pt);
  \node[font=\small] at (0.95,0) {$A$};
  \node[font=\small] at (2.15,0) {$\mathrm{non}\,A$};
  \node[font=\small,color=warn,align=center] at (1.5,-1.85) {$\partial A = A\cap\mathrm{non}\,A$:\\ the shared edge (dimension 1)};
  \node[font=\small,align=center] at (1.5,1.85) {$X$: two triangles (dimension 2)};
  \begin{scope}[xshift=4.8cm]
    \coordinate (a) at (0,-1.1); \coordinate (b) at (2.4,-1.1); \coordinate (c) at (1.2,1.0);
    \draw[warn,line width=2.2pt] (a) -- (b) -- (c) -- cycle;
    \foreach \v in {a,b,c} \fill[warn] (\v) circle (2.2pt);
    \node[font=\small,align=center] at (1.2,-0.35) {core $=\emptyset$};
    \node[font=\small,align=center] at (1.2,1.6) {$\partial\Delta^2\subseteq\Delta^2$};
    \node[font=\small,color=warn,align=center] at (1.2,-1.85) {pure boundary:\\ $\mathrm{non}(\partial\Delta^2)=\Delta^2$, so $\partial(\partial\Delta^2)=\partial\Delta^2$};
  \end{scope}
\end{tikzpicture}
\caption{Left: in a 2-dimensional simplicial set, the co-Heyting boundary of a part is 1-dimensional and is exactly where $A$ and its negation overlap (Proposition~\ref{prop:boundary}). Right: the simplicial sphere is a pure boundary, with empty core.}
\label{fig:boundary}
\end{figure}

\paragraph{Relation to Menni's results.} Proposition~\ref{prop:boundary} says that $n$-skeletal simplicial sets have $(n-1)$-skeletal boundaries in Menni's sense, and it can be derived from his work. By Theorem~5.3 and Example~6.4 of Menni (2024a), each representable $\Delta[k]$ with $k \le n$ has $(n-1)$-skeletal boundaries, since every proper subobject of $\Delta[k]$ is generated by faces of dimension below $k$. Every $n$-skeletal simplicial set is a quotient of a coproduct of such representables, and having $\ell$-skeletal boundaries is preserved by coproducts and by epimorphic images (Menni 2019, Lemmas~3.6 and 3.4; simplicial sets have monic skeleta, Example~2.3). The proof above is a direct alternative. It argues simplex by simplex through the Eilenberg--Zilber lemma instead of through closure properties, and it identifies the boundary concretely as the faces that $A$ shares with simplices outside it. The converse fails: Menni (2019, Example~1.5) gives a simplicial set with discrete boundaries that is not 1-skeletal. Menni's setting of categories with split-epi/mono factorizations is the natural general one for statements of this kind. It covers $\Delta$, and the non-empty finite sets underlying the symmetric sets of Hora, Kamio and Maehara, and it is close to the property that Kennett et al.\ (2011, Remark~1.2) identify as driving their own proofs: degree-lowering maps determined by their sections. A second observation links boundaries to coskeletality. The simplicial sphere $\partial\Delta^k$, as a subobject of $\Delta^k$, is its own co-Heyting boundary: $\mathrm{non}(\partial\Delta^k)$ is all of $\Delta^k$, and its core is empty. It is a \emph{pure boundary} (Figure~\ref{fig:boundary}). Coskeletality says that such pure boundaries have unique fillers above a certain dimension. Menni's distinction between successor and Aufhebung sharpens the question raised by Thesis~3. Skeletal boundaries govern the successor, while coskeletality, the unique filling of pure boundaries, governs the Aufhebung. At level~0 Menni (2019) describes the Aufhebung through boundaries. Whether boundary methods describe the Aufhebung at higher levels, as the least level above which pure boundaries determine their interiors, appears to be open.

What this paper adds here is interpretive rather than mathematical. Hegel gives the limit two determinations (Thesis~3). In the first, something is what it is only in its limit, as the point is the limit of the line. In the second, the limit is the unrest that propels the something beyond itself. Menni's results give these two determinations distinct mathematical counterparts. The first corresponds to skeletal boundaries and the successor, a step of exactly one dimension. The second corresponds to the Aufhebung, the passage to the level at which what was built becomes determined, which in simplicial sets is a step from $n$ to $2n-1$. Read this way, the difference between successor and Aufhebung that Menni establishes is the difference between Hegel's two determinations of the limit.

\subsection{Internalising levels in modal homotopy type theory}

A level is an adjoint pair $\Sk\dashv\Csk$ of an idempotent comonad and monad. That is exactly the shape of the adjoint modalities studied in modal homotopy type theory, where the cohesive triple $\textstyle\int\dashv\flat\dashv\sharp$ is primitive. The resolution condition $\Csk_j\Sk_i\simeq\Sk_i$ is an equation between modalities, so it can be stated internally whenever both levels are available as modalities. Two projects follow. One is to prove the Aufhebung facts internally for the cohesive and differentially cohesive chains, which would answer the presuppositionlessness objection in part. The other concerns simplicial type theory, which is modelled in simplicial spaces and has recently been extended with modalities. It is the natural setting in which to ask whether the $2n-1$ law has a synthetic, homotopy-invariant form.

\subsection{Contradiction at the boundary}\label{sec:contradiction}

The co-Heyting negation of Section~\ref{sec:boundaries} violates non-contradiction: $A\cap\mathrm{non}\,A$ is in general non-empty, and it is exactly the boundary. So the categorical tradition has its own paraconsistent negation. It is not stipulated but arises from the same presheaf structure that carries the levels. Lawvere also proved that this negation is stable under substitution only when the base category is a groupoid, and that in that case everything collapses to a Boolean algebra. A dialectical reading suggests itself: contradiction lives only where there are non-invertible relations, where things are parts of other things rather than merely identical to them. A paper that set these facts beside Priest's account of the logical structure of dialectic (in Ficara and Priest 2024) and Reyes and Zolfaghari's bi-Heyting modal logic (1996) would let the two literatures of Section~\ref{sec:reception} meet. It would also answer the strongest objection of Section~\ref{sec:objections}.

\section{Conclusion}

Lawvere's 1992 prediction has been fulfilled on the mathematical side. Hegelian notions have become exact definitions with sharp, hard-won values: $n+1$, $2n$, $2n-1$. Lawvere posed a Hegelian open problem in 2009, and it was solved in 2025. What has not happened is the philosophical uptake, the step of asking what the values mean.

I have argued that they mean a good deal. Within a fixed category of being, the dialectical advance is immanent, unique and discontinuous, with a measurable nodal line. Across categories of being, it varies lawfully, which supports reading the \emph{Logic} as a schema with many models. Sublation has a precise content: the passage from being built up from below to being fixed by one's boundaries. Oppositions drawn within logic, between decidable and double-negation-stable, turn out to be objective, spatial oppositions. And Hegel's opening triad is true in some worlds and false in others.

None of this shows that Hegel was doing topos theory, and none of it settles what Hegel meant. It does change the terms of the debate. Questions that were open to endless reinterpretation, such as whether the advance is necessary and what is preserved in sublation, now have models in which they have definite answers. The open problems are also clear. Can Menni's boundary methods, which capture the successor of a level, be extended to its Aufhebung? Can levels be internalised in modal homotopy type theory? Can the categorical and paraconsistent readings of contradiction be brought together at the boundary? Each is a concrete project, and each would carry Lawvere's programme further on its philosophical side.

\section*{References}
\small
\begin{itemize}[leftmargin=1.2em,itemsep=2pt,label={}]
\item Corfield, D. (2020). \emph{Modal Homotopy Type Theory: The Prospect of a New Logic for Philosophy}. Oxford University Press.
\item Corrêa, N. K. ``Axiomatic methods: Lawvere's mathematical interpretation of Hegel's logic.'' PhilArchive, \url{https://philarchive.org/archive/CORMAA-3v1}.
\item Ficara, E. (2021). \emph{The Form of Truth: Hegel's Philosophical Logic}. De Gruyter. \url{https://doi.org/10.1515/9783110703719}.
\item Ficara, E. and Priest, G. (eds.) (2024). \emph{The Formalization of Dialectics}. Routledge. Includes Priest, ``The logical structure of dialectic'', and Redding, ``Intuitionist and classical dimensions of Hegel's hybrid logic''.
\item Hegel, G. W. F. (1812--1816; Doctrine of Being rev.\ 1832). \emph{Wissenschaft der Logik}.
\item Hegel, G. W. F. (1985). \emph{Wissenschaft der Logik. Erster Teil: Die objektive Logik. Erster Band: Die Lehre vom Sein (1832)}. Ed.\ F. Hogemann and W. Jaeschke. \emph{Gesammelte Werke}, vol.~21. Hamburg: Felix Meiner. Cited as GW~21 with page number.
\item Hegel, G. W. F. (1969). \emph{Hegel's Science of Logic}. Trans.\ A. V. Miller. George Allen \& Unwin (Muirhead Library of Philosophy).
\item Hegel, G. W. F. (2010). \emph{The Science of Logic}. Trans.\ and ed.\ G. di Giovanni. Cambridge University Press.
\item Hora, R., Kamio, Y. and Maehara, Y. (2025). ``Lawvere's fourth open problem: levels in the topos of symmetric simplicial sets.'' arXiv:2503.03439.
\item Johnstone, P. T. (2002). \emph{Sketches of an Elephant}, vol.~1, \S A4.5. Oxford University Press.
\item Kelly, G. M. and Lawvere, F. W. (1989). ``On the complete lattice of essential localizations.'' \emph{Bulletin de la Société Mathématique de Belgique, Sér.~A} 41(2): 289--319.
\item Kennett, M. R. C. and Zaks, M. (2002). ``Analysis of levels in a topos.'' Preprint.
\item Kennett, C., Riehl, E., Roy, M. and Zaks, M. (2011). ``Levels in the toposes of simplicial sets and cubical sets.'' \emph{Journal of Pure and Applied Algebra} 215: 949--961. arXiv:1003.5944.
\item Lawvere, F. W. (1991a). ``Intrinsic co-Heyting boundaries and the Leibniz rule in certain toposes.'' In \emph{Category Theory (Como 1990)}, Springer LNM 1488.
\item Lawvere, F. W. (1991b). ``Some thoughts on the future of category theory.'' In \emph{Category Theory (Como 1990)}, Springer LNM 1488, 1--13.
\item Lawvere, F. W. (1992). ``Categories of space and quantity.'' In J. Echeverría et al. (eds.), \emph{The Space of Mathematics}. De Gruyter.
\item Lawvere, F. W. (1994). ``Tools for the advancement of objective logic: closed categories and toposes.'' In J. Macnamara and G. E. Reyes (eds.), \emph{The Logical Foundations of Cognition}. Oxford University Press, 43--56.
\item Lawvere, F. W. (1996). ``Unity and identity of opposites in calculus and physics.'' \emph{Applied Categorical Structures} 4: 167--174.
\item Lawvere, F. W. (2007). ``Axiomatic cohesion.'' \emph{Theory and Applications of Categories} 19: 41--49.
\item Lawvere, F. W. (2009). ``Open problems in topos theory.'' 88th Peripatetic Seminar on Sheaves and Logic. Available via lawverearchives.com.
\item Lawvere, F. W. and Menni, M. (2015). ``Internal choice holds in the discrete part of any cohesive topos satisfying stable connected codiscreteness.'' \emph{Theory and Applications of Categories} 30(26): 909--932.
\item Marmolejo, F. and Menni, M. (2019). ``Level $\varepsilon$.'' \emph{Cahiers de Topologie et Géométrie Différentielle Catégoriques} 60(4): 450--477.
\item Maybee, J. E. (2016, rev.\ 2020). ``Hegel's Dialectics.'' \emph{Stanford Encyclopedia of Philosophy}.
\item Menni, M. (2018). ``The unity and identity of decidable objects and double-negation sheaves.'' \emph{Journal of Symbolic Logic}, published online 21 December 2018. arXiv:1911.13139.
\item Menni, M. (2019). ``Monic skeleta, boundaries, Aufhebung, and the meaning of `one-dimensionality'.'' \emph{Theory and Applications of Categories} 34(25): 714--735.
\item Menni, M. (2024a). ``The successive dimension, without elegance.'' \emph{Proceedings of the American Mathematical Society} 152(3): 1337--1354. arXiv:2308.04584.
\item Menni, M. (2024b). ``The étendue of a combinatorial space and its dimension.'' \emph{Advances in Mathematics} 459: 110029. arXiv:2411.19863.
\item nLab. ``Aufhebung''; ``adjoint modality''; ``objective logic''. \url{https://ncatlab.org}.
\item Protin, C. (2025). ``Hegel and Modern Topology.'' arXiv:2501.02367.
\item Reyes, G. E. and Zolfaghari, H. (1996). ``Bi-Heyting algebras, toposes and modalities.'' \emph{Journal of Philosophical Logic} 25(1): 25--43.
\item Rodin, A. (2014). \emph{Axiomatic Method and Category Theory}. Synthese Library 364. Springer. arXiv:1210.1478.
\item Roy, M. (1997). \emph{The Topos of Ball Complexes}. PhD thesis, State University of New York at Buffalo.
\item Schreiber, U. (2017). \emph{Differential Cohomology in a Cohesive $\infty$-Topos}. arXiv:1310.7930, 2017 version.
\item Zaks, M. (1986). ``Does $n$-skeletal imply $n+1$-coskeletal?'' Preprint.
\item Shulman, M. (2018). ``Brouwer's fixed-point theorem in real-cohesive homotopy type theory.'' \emph{Mathematical Structures in Computer Science} 28.
\end{itemize}

\end{document}